\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\pproof}[1]{\par\noindent\hyperref[#1]{\textit{Proof in Section~\ref*{#1}.}}}
\numberwithin{equation}{section}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}
\title[Integral Hodge lattices on elliptic products]{Integral Hodge lattices on products of isogenous elliptic curves with repeated and ramified directions}

\newcommand{\F}{\mathbb F}

\newcommand{\HH}{\mathcal H}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Integral Hodge lattices on products of isogenous elliptic curves with repeated and ramified directions}}
\begin{document}
\begin{abstract}
For non-CM elliptic curves in one isogeny class, we treat the
local configuration in which the homology lattices point in
distinct residual directions from a common vertex. Depths may
coincide. We compute every elementary divisor of the lattice
generated by divisor products in the multilinear Hodge lattice.
Modulo products on proper subsets the quotient is cyclic of order
given by the smallest depth. We deduce algebraicity in all
degrees for products satisfying this local condition or a common
lattice condition at each prime. This includes families of ten
distinct cyclic neighbours with a nontrivial integral obstruction
to generation from smaller products. We compute the Smith
correction for a common initial segment at the two extreme
depths. At equal depth we treat arbitrarily many copies of
six types by restriction to a conic, and up to ten slots with independently splitting
double directions.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Let $E_i$ be mutually isogenous complex elliptic curves without
complex multiplication (CM). Mark their rational first homology
in one rational plane $V$ by isogenies, with integral lattices
$L_i$. The markings may be rescaled independently over $\Q$.
For a set $S$ of $2m$ slots let $\HH(S)$ be the integral Hodge
classes in $\bigotimes_{i\in S}H^1(E_i,\Z)$ of type $(m,m)$.
View these as multilinear forms on the $L_i$. Let $\mathcal D(S)$
be the span of products of integral mixed divisor classes over
pair partitions. Let $\Pi(S)$ be the span of products of integral
Hodge classes on two complementary nonempty proper subsets.
We work with $R=\Z_p$ at a prime $p$, writing a subscript $p$
for tensoring with $R$ and $v_p(p)=1$.

We study the following condition at $p$. In a basis of a common
lattice in $V\otimes\Q_p$, up to independent homotheties, write
\begin{equation}\label{loc}
 L_{i,p}=R x_i+R p^{d_i}z_i,\quad d_i\ge0,\qquad
 \det(x_i,z_i),\ \det(x_i,x_j)\in R^\times\quad(i\ne j).
\end{equation}
All $x_i,z_i$ are integral. Positive-depth vertices thus lie on
distinct rays leaving the centre of the Bruhat--Tits tree. A
depth-zero slot can be given any unused direction. The condition
allows at most $p+1$ slots locally. We also use a separate case
with all lattices homothetic and no bound on their number.
Sort $S$ by nondecreasing depth, breaking ties arbitrarily.

For an even set $B$ of $2r$ slots write $I_B$ for its first
$r-1$ slots. To specify the partitions $\mathcal P_m$, take a rooted ordered tree with $m$ edges. List the sizes $a_1,\ldots,a_b$ of the nonroot levels from the deepest upward, and set $a_{b+1}=1$. For level $j$, let $\sigma_j$ consist of $a_j$ zeros in the child groups of the $a_{j+1}$ parents in order, with one separating consecutive groups. Read the slots as the word
$1^{a_1-1}(0\sigma_1)\cdots(0\sigma_b)$.
The $j$th block consists of the zeros of parenthesis $j$ and the ones of the preceding parenthesis, using the initial run of ones for $j=1$. Let $\mathcal P_m$ consist of these partitions as the tree varies. Lemma~\ref{tree} verifies the count. For $P\in\mathcal P_m$ put
$I(P)=\bigcup_{B\in P} I_B$ and $w(P)=\sum_{i\in I(P)}d_i$.

\begin{introtheorem}\label{smith}
Under \eqref{loc}, the lattice $\HH(S)_p$ has a basis of
algebraic classes up to $p$-adic units. The elementary divisors
of the inclusion $\mathcal D(S)_p\subset\HH(S)_p$, including
units and with multiplicity, are
\[
                  \{p^{w(P)}:P\in\mathcal P_m\}.
\]
If $m\ge2$ then $\HH(S)_p/\Pi(S)_p\simeq R/p^{d_1}R$.
\end{introtheorem}
\pproof{proof}
\begin{introcorollary}\label{global}
Suppose at each prime either all lattices are homothetic or
\eqref{loc} holds. The integral Hodge conjecture holds in every
degree on the product, with classes generated by abelian
subvarieties. For ten distinct lines modulo $p\ge11$ and a
common positive depth $d$ at that prime, with the lattices
equal elsewhere, the multilinear quotient by proper products
is cyclic of order $p^d$. The exponents for divisor products
are $0,d,2d,3d,4d$ with multiplicities $1,7,18,15,1$.
\end{introcorollary}
\pproof{examples}

Rudd \cite{R} formulates the integral association conjecture
and the problem of ten non-CM slots. We rely on his balancing
lemma and adapt his Veronese determinant and plane-tree selectors.
His depth-gap theorem in \cite{R} imposes strict gaps larger
than a sum of pair valuations. That sum is zero here. The
additional cases have ties. Our elementary-divisor calculation
uses the same family twice, once at the centre and once on
the actual lattices. We do not treat arbitrary ten slots.
Question 5.3 of \cite{LR} consequently remains open in general.

\begin{introtheorem}\label{new}
The local algebraicity assertion holds also in each of the
following configurations.
\begin{enumerate}
\item The first and last slots in depth order may share an
initial segment of length $c\le d_1$ while all other directions
are distinct. The last cyclic quotient then has order $p^{d_1-c}$
for $m\ge2$.
\item There are at most six distinct lattice types at equal
depth with distinct initial directions between types, and
arbitrary repetitions.
\item At equal depth on at most ten slots, one of the following
two global conditions holds. Either every occupied residual
direction carries copies of a single lattice, or every residual
direction carries at most two slots with arbitrary independent
contact lengths.
\end{enumerate}
\end{introtheorem}
The precise Smith formulas for the first two claims and for
equal repeated lattices through ten slots appear in
Propositions~\ref{collision}, \ref{fiveformula}, \ref{sixformula} and
\ref{mergedten}. The splitting result is
Proposition~\ref{twigsprop}. Rudd's four-type result allows
arbitrary geometry at four types. Our six-type statement
requires equal depth and distinct initial directions.

\section{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[node distance=6mm and 6mm,every node/.style={align=center,draw=black!80,rounded corners,inner sep=4pt,font=\small}]
\node[dashed,draw=citeblue] (a) {Rudd \cite{R}: balancing\\and selectors};
\node[right=of a] (b) {Leading words\\with ties};
\node[thick,fill=black!6,right=of b] (c) {Two bases\\Theorem~\ref{smith}};
\node[below=of b] (d) {Expansion at\\one slot};
\node[thick,fill=black!6,below=of c] (e) {Quotient by\\proper products};
\foreach \x/\y in {a/b,b/c,c/e,d/e}{\draw[-{Stealth}](\x)--(\y);}
\end{tikzpicture}
\end{center}
The dashed box marks the external input. Heavy borders mark the basis and quotient assertions. The later variants replace the selector calculation when two directions meet.
The rational Hodge group is $\mathrm{SL}_2$ in the common
marking. Indeed the Hodge group of an elliptic curve is
connected reductive inside $\mathrm{SL}_2$, and a proper such
subgroup containing the Hodge circle would be a torus, contrary
to the endomorphism hypothesis. Isogenies identify the actions.
The rational invariant rank in $2m$ slots is the Catalan number
$C_m=\binom{2m}{m}-\binom{2m}{m-1}$ by subtracting weight two
from weight zero in the standard tensor power. Integral classes
are the intersection with the lattice, and the same description
holds after completion by flatness.

\section{The determinant and its initial coordinates}
We can take $x_i,z_i$ and the ambient basis rational by choosing
sufficiently close rational approximations. Lattice membership
and the basis conditions are open, and homotheties only require
rational powers of $p$. For $x=(a,b)$ write
$\nu_h(x)=(a^h,a^{h-1}b,\ldots,b^h)$.
For $B$ of size $2r$ use the invariant multilinear form
\[
 G_B(w)=\det\left(\nu_{r-1}(x_i)\otimes w_i\right)_{i\in B}
\]
whose columns are ordered by slots. Invariance means simultaneous
$\mathrm{SL}_2$ action on the $w_i$. By the class formula and
balancing lemma of \cite[\S\S2--3]{R}, the primitive generator of
this rational line in $\HH(B)$, when nonzero, is up to sign the
multilinear projection of the class of an abelian subvariety.
Indeed its rational matrix has rows $\nu_{r-1}(x_i)$ and full
column rank by Vandermonde. The projection is algebraic by the
integral degree-one projectors on elliptic curves. We use only
this conclusion of balancing.

\begin{lemma}\label{val}
Evaluate $G_B$ on $p^{d_i}z_i$ at slots $J\subset B$ and on
$x_i$ elsewhere. The value is zero for $|J|<r-1$. For
$|J|=r-1$ its valuation is exactly $\sum_{i\in J}d_i$, and for
$|J|>r-1$ it is at least that sum.
\end{lemma}
\begin{proof}
Remove the powers of $p$. For $r>1$ use the surjection
$R^r\otimes R^2\to R^{r-1}$ given on $q\otimes(c,d)$ by
$(dq_j-cq_{j+1})_{0\le j<r-1}$. The images of the columns are
$\det(x_i,w_i)\nu_{r-2}(x_i)$. In its free kernel the columns
with $w_i=x_i$ have coordinates $\nu_r(x_i)$, by taking the
first horizontal coordinate and all vertical coordinates.
More than $r+1$ such columns give zero determinant. With
$r+1$ the determinant is, up to sign, the product of the two
Vandermonde determinants on $J$ and its complement times the
$\det(x_i,z_i)$ for $i\in J$. All are units. For larger $J$
integrality suffices. For $r=1$ use $\det(w_i,w_j)$ directly.
\end{proof}

Order the coordinates by increasing size of $J$, then by
lexicographic order with membership first. In this order the
first unit of
\[
 Z_B=p^{-\sum_{i\in I_B}d_i}G_B
\]
occurs at $I_B$ and all coordinates are integral. Other coordinates
may be units. This is the change needed for equal depths.
The class $Z_B$ is a local unit multiple of the primitive generator
above since the integral Hodge lattice is saturated.

\begin{lemma}[Rudd's selectors {\cite[\S6]{R}}]\label{tree}
There is a family $\mathcal P_m$ of $C_m$ even-block partitions
with distinct $I(P)$, including the one-block partition.
\end{lemma}
\begin{proof}
For a plane rooted tree with $m$ edges let the nonroot levels
from deepest to shallowest have sizes $a_1,\ldots,a_b$ and
put $a_{b+1}=1$. Record the child counts at level $j$ by a
word $\sigma_j$ of $a_j$ zeros, one per child, separated into
$a_{j+1}$ consecutive groups by $a_{j+1}-1$ ones. Empty groups
are allowed. Write the string
\[
       1^{a_1-1}\,(0\sigma_1)\cdots(0\sigma_b).
\]
Make a block of the zeros of each parenthesis together with the
ones of the previous parenthesis, using the initial run for
the first. It has $2a_j$ slots and selects exactly its $a_j-1$
ones. The string has length $2m$ and records $I(P)$.
It recovers $a_1$ from the initial run, then each parenthesis
by stopping before the next zero after its $a_j+1$ zeros.
The intervening ones give the next size, and the last parenthesis
ends at the end of the string. Thus the tree is recovered.
Plane trees are counted by $C_m$ via the Dyck path of a contour
traversal. The tree of height one gives one block.
\end{proof}

\section{Two bases and the last quotient}\label{proof}
\begin{proof}[Proof of Theorem~\ref{smith}]
For $P\in\mathcal P_m$ put $Z_P=\prod_{B\in P}Z_B$ on disjoint
slots, choosing tensor order consistently. Its first unit is
at $I(P)$, since the least allowed support sizes add and the
lexicographic choice is compatible with restriction to disjoint
subsets. By Lemma~\ref{tree} the reduction has a unit triangular
minor of size $C_m$. The resulting elements are independent over $R$ and span a saturated submodule of the full tensor lattice, since projection onto the minor splits the inclusion. Their rational span already has the dimension of the invariant subspace. Intersecting that span with the full lattice therefore gives exactly their $R$-span.

For the second basis replace all depths by zero while keeping
the $x_i,z_i$. The same proof gives the basis $G_P=\prod G_B$
on the common central lattice. Its invariant lattice there is
generated by products of alternating brackets $[ij]=\det(w_i,w_j)$.
Indeed each Dyck word with $m$ opening and $m$ closing letters
gives a product by pairing closings with the last unmatched opening.
In a common basis the leading coordinate of the product chooses
the first vector at openings and the second at closings. With
the first vector preferred these distinct leading coordinates
give a full unit minor.

Restricting the central lattice of forms to the actual slots is
injective. Every bracket remains primitive since
$\det(x_i,x_j)$ is a unit, so the image of the central invariant
lattice is exactly $\mathcal D(S)_p$ by the integral $(1,1)$
theorem. Therefore $G_P=p^{w(P)}Z_P$ supplies a diagonal basis
of this inclusion. Sorting by $w(P)$ gives Smith form.

All but the one-block vector $Z_S$ are proper products. In the
coordinate $I_S$ each product on a partition of $b\ge2$ blocks
in the corresponding bases is divisible by $p^{d_1(b-1)}$.
Indeed a nonzero evaluation must use at least $r-1$ second
letters in each block of size $2r$, whose sum over the blocks
is $m-b$. The coordinate uses $m-1$ letters in total.
Lemma~\ref{val} charges at least $d_1$ per additional letter
after the normalising powers are removed. Applying the same
basis construction on the two smaller sets shows that the
coordinate kills $\Pi(S)_p$ modulo $p^{d_1}$. It is a unit on
$Z_S$.

For the reverse divisibility use a common determinant-one basis
change sending $x_1$ to $(1,0)$. It changes the Veronese rows
by an invertible matrix of unit determinant. Expand $G_S$ in
the first two rows, corresponding to the first Veronese
coordinate. Column one has support only there, so
\[
 G_S=\sum_{j>1}\epsilon_j a_j^{m-1}
       \left(\prod_{i\ne1,j} b_i\right)[1j]G_{S\setminus\{1,j\}},
 \qquad x_i=(a_i,b_i),\qquad \epsilon_j\in\{1,-1\}.
\]
In fact the remaining rows in column $i$ have a common factor
$b_i$, leaving the smaller Veronese column. On the complement
of $\{1,j\}$ the sum of its $m-2$ smallest depths is at least
$d_2+\cdots+d_{m-1}$. Dividing the expansion by this last power
of $p$ puts $p^{d_1}Z_S$ in $\Pi(S)_p$. This proves
Theorem~\ref{smith}.
\end{proof}

\section{Global consequence and examples}\label{examples}
\begin{proof}[Proof of Corollary~\ref{global}]
A product of elliptic curves has integral K\"unneth projectors
from the origin and diagonal. Slots of degrees zero and two are
algebraic. Each remaining even set of degree-one slots inherits
\eqref{loc} or the homothety case at each prime. In the latter
case the bracket proof above applies directly. In the former
case balancing gives algebraic generators. Their projections
lie in the integral span of abelian subvariety classes because
the projectors are combinations of identity, insertion of an
origin and projection along a factor. Pushforward under a
projection gives zero or a multiple of the image, and restriction
to an origin gives the fibre class (zero for a constant map).
Components that are translates have the same cohomology class.
The finitely generated quotient therefore vanishes at each prime
and hence integrally.

Start now with a non-CM elliptic curve $\C/L$ and choose $2m$
distinct directions $x_i$ modulo $p$ in $L$. For positive $d_i$
take the curves with lattices $\Z x_i+p^{d_i}L$, using primitive
integral representatives. The maps to the initial curve are
cyclic of degrees $p^{d_i}$. Away from $p$ all lattices coincide.
At $p$ the hypotheses hold. For $m=5$ and all $d_i=d$,
the number of trees of height $b=5,4,3,2,1$ respectively is
$1,7,18,15,1$, by the construction of Lemma~\ref{tree}.
Here $|I(P)|=5-b$. This proves Corollary~\ref{global}.
\end{proof}
It verifies the association assertion in this configuration,
including the case of equal depths outside the strict gap
hypothesis. The cases of repeated directions treated below still leave general branching open.

\section{One common initial segment}\label{branch}
In this section the slots are numbered $1,\dots,n$ with $n=2m$,
in nondecreasing depth order. Suppose the hypotheses of
\eqref{loc} except for the pair $1,n$, with
\begin{equation}\label{one}
 v_p(\det(x_1,x_n))=c,\qquad 0<c\le d_1.
\end{equation}
This includes coincident end lattices when $d_n=d_1=c$.
Put $S'=\{2,\dots,n-1\}$. For $P'\in\mathcal P_{m-1}$ on $S'$
write $w'(P')$ for its selector weight.

\begin{prop}\label{collision}
For $m\ge2$ the lattice $\HH(S)_p$ still has the algebraic
basis $Z_P$ of Section~\ref{proof}. To obtain all Smith exponents
of $\mathcal D(S)_p$, start with the multiset in Theorem~\ref{smith}.
For each $P'$ replace one occurrence of
$d_1+w'(P')$ by $d_1+w'(P')-c$. All the indicated occurrences exist.
In addition
\[
                 \HH(S)_p/\Pi(S)_p\simeq R/p^{d_1-c}R.
\]
\end{prop}
\begin{proof}
No plane-tree partition used above has the two extremes as
a two-element block. Indeed in a tree of height at least two
the first position belongs to block one and the last to the
last block. For height one there is only the full block.
Whenever both slots belong to a block, its selector separates
them. Thus both Vandermonde determinants for the first possible
coordinate are units. The estimates at all other positions in
Lemma~\ref{val} hold as lower bounds. This proves the basis assertion
both on the true lattices and on the central lattice, where we
only need the raw $G_P$. The same reasoning applies to any smaller
even set containing both ends and at least four slots.

Write $H_0$ for the central invariant lattice, identified with
its restriction. Since only $[1n]$ acquires content, and that
content is $p^c$, we have
\[
 \mathcal D(S)_p=H_0+
    \sum_{P'\in\mathcal P_{m-1}} R p^{-c}F_{P'},
 \qquad F_{P'}=[1n]G_{P'}.
\]
Here $G_{P'}$ generates, as $P'$ varies, the central lattice on
the complementary slots, by Section~\ref{proof}.

Order all central coordinates first by the weight
$\sum_{i\in J}d_i$, then by cardinality and then as before.
The first nonzero coordinate of every $G_P$ is its selector,
with unit value. In fact a nonzero value requires at least the
prescribed number of second letters in every block. Modulo $p^c$
the first nonzero coordinate of $F_{P'}$ is
$\{1\}\cup I(P')$, again with unit value. Indeed the constant
coordinate of the bracket vanishes modulo $p^c$ and its
slot-one second letter is preferred to its slot-$n$ second letter.
These initial coordinates are all distinct as $P'$ varies.

Expand $F_{P'}$ in the $G_P$ basis. The first coefficient nonzero
modulo $p^c$ has to correspond to the very same initial coordinate,
by the triangular unit pivots. In particular those coordinates
all occur as selectors. Remove from this expansion the terms
strictly before this pivot and call the result $F'_{P'}$.
The change is in $p^cH_0$. Replace the corresponding $G_P$ by
$F'_{P'}$ simultaneously. The new vectors form a triangular
basis with unit diagonal entries up to units. Dividing each vector
of the new basis by $p$ to the power of its pivot weight still
gives a basis for $\HH(S)_p$, since the off-diagonal coefficients
in the normalised bases only gain nonnegative powers of $p$.
In the new central basis the divisor lattice thus enlarges
exactly the indicated directions by $p^{-c}$. This proves the
Smith assertion.

Only the full block remains modulo proper products. At its
selector the previous lower bound on proper products loses
at most $c$ from the possible isolated bracket $p^{-c}[1n]$.
For the opposite bound expand at slot one as in
Section~\ref{proof}. In each term with $j\ne n$ the coefficient
contains $b_n$ of valuation $c$. For $j=n$ the bracket contributes
that same factor relative to its primitive generator. In both
cases the remaining normalisation supplies at least
$d_2+\cdots+d_{m-1}$ further powers of $p$. Thus
$p^{d_1-c} Z_S\in\Pi(S)_p$, as required.
\end{proof}

For example at ten slots with all depths $d$ we subtract
$c$ from $1,5,7,1$ occurrences at $d,2d,3d,4d$, respectively,
using the eight-slot complement. The index for divisor products
therefore changes from $p^{92d}$ to $p^{92d-14c}$.

\section{Repeated lattices and polynomial invariants}\label{repeat}
We next allow repeated slots in each of $g$ types. The types
are lattices of the form \eqref{loc} with distinct directions
between types, all at a common depth $d>0$. Individual
homotheties have been removed. Write $n_i$ for the number of
slots in type $i$. The case $d=0$ is already covered by the
central bracket basis. We use a reduction to polynomial
invariants related to Rudd's merging procedure in
\cite[file 05a]{R}. In particular his theorem already treats
four arbitrary types.

For nonnegative $a_i$ write $D(a)$ for the dimension of the
rational invariant polynomials in $g$ vectors of respective
degrees $a_i$. At total degree $2s$ it is the coefficient of
$z^s$ minus that of $z^{s-1}$ in
$\prod_i(1+z+\cdots+z^{a_i})$ by the weight calculation.
For each $0\le k_i\le n_i/2$ put
\[
 a_i=n_i-2k_i,\qquad
 b(n_i,k_i)=\binom{n_i}{k_i}-\binom{n_i}{k_i-1}.
\]
A product of determinant blocks on these $a_i$ slots will
always use distinct types within each block. Evaluate its
central form after identifying all the arguments within each
type, writing the common vector as $x_i+t_i z_i$.
Call the sum of $r-1$ over its blocks of size $2r$ its order $j$.
The terms of total degree below $j$ vanish by Lemma~\ref{val}.
We call the degree $j$ part its initial polynomial.

\begin{lemma}\label{merge}
Suppose for each $a$ one can choose $D(a)$ such products whose
initial polynomials are independent modulo $p$. Then $\HH(S)_p$
has an algebraic basis up to units. The multiset of Smith
exponents for $\mathcal D(S)_p$ consists of $dj$ for each chosen
product of order $j$, repeated $\prod_i b(n_i,k_i)$ times,
over all $k$. If a type occurs more than once and $m\ge2$,
$\Pi(S)_p=\HH(S)_p$.
\end{lemma}
\begin{proof}
In the $n_i$ labelled slots of type $i$, take $k_i$ disjoint
noncrossing arcs with no free position under an arc. Their
number is $b(n_i,k_i)$, since recording an opening at each
unmatched position also gives precisely the ballot words with
$k_i$ closings. Insert a primitive internal bracket on each
arc. On all free positions place the indicated products of
determinants, dividing by $p^{dj}$ for the actual lattices.

Here are details of the necessary tensor filtration over a
field, including characteristic two. In $n$ slots with dual
basis $X,Y$, order words with $X>Y$. Insert $XY-YX$ on each
arc and place $Y^hX^{n-2k-h}$ in free positions, in order.
These tensors are a basis as $k$, the pattern and $h$ vary.
Their leading words are distinct and exhaustive by greedy
pairing of an $X$ with a subsequent $Y$ in stack order. No
unmatched letter lies under an arc. Filter by at least $k$
brackets. A tensor carrying any $k$ brackets on disjoint pairs
is in the span of basis tensors having at least $k$ arcs.
To see this, remove crossings by the Pl\"ucker relation and
remove a free letter under an arc by the identity
$[13]e_2=[12]e_3+[23]e_1$ for a common letter $e$.
For termination, first minimise the number of crossings by
smoothing crossings in a planar drawing with the boundary
positions in order. Each smoothing removes a crossing, and
straight chords require at most as many crossings as the
resulting curves. In a noncrossing pattern, move the free
letter using an innermost arc covering some free position.
This creates no crossing and decreases total arc length.
Finally sorting the free letters costs terms with one extra
bracket, treated by descending induction on $k$.
Consequently at fixed arc pattern modulo higher filtration the
remaining tensor is its ordinary polynomial on equal vectors.
The basis of words just exhibited shows independence across arc
patterns. The argument applies to each type separately, taking
the tensor product filtration by total number of internal arcs.

The placed normalised forms have independent images in this
filtration modulo $p$. In fact after identifying the free
variables within types, inserting $x_i+p^dt_i z_i$ and
dividing by $p^{dj}$ leaves exactly the initial polynomial
modulo $p$. The count of the resulting basis vectors is the
rational invariant dimension by the character identity
\[
 (u+u^{-1})^n=\sum_{k=0}^{\lfloor n/2\rfloor}
 b(n,k)(u^{n-2k}+u^{n-2k-2}+\cdots+u^{2k-n}).
\]
Thus the normalised forms span the saturated lattice.
Each factor is algebraic by balancing or the divisor theorem.

For the divisor calculation perform the same construction
on central lattices, using the unnormalised determinants.
Their merged polynomials are still independent modulo $p$
by looking at the least degree in a putative relation and
then proceeding by degree. Hence the central invariant
lattice has this integral basis, compatible with the filtration.
More explicitly, a central invariant with at least $k$ internal
brackets in total has in its basis expansion only terms of
filtration at least $k$, since the graded leading images are
independent already over the fraction field.

On restricting central forms, each internal bracket acquires
a factor $p^d$ relative to a primitive bracket. The other
brackets are primitive. A product of primitive brackets with
$k$ internal pairs is therefore $p^{-dk}$ times the restriction
of a central product. Expand the latter in the central basis.
All terms have at least $k$ internal pairs, so after the division
each is an integral multiple of the corresponding basis vector
with primitive internal pairs and raw determinant blocks.
Conversely these last vectors are in $\mathcal D(S)_p$ by
expanding each block into central bracket products. This proves
the diagonal assertion. A repeated type rules out a single
full determinant block, proving the last claim.
\end{proof}

\section{Five types with unrestricted multiplicities}\label{five}
Assume the equal-depth condition in Section~\ref{repeat}
for five types. Allow $n_i=0$ to include fewer types.
If necessary complete the unused directions over a finite
unramified extension whose residue field has at least five
projective points. Read the auxiliary linear algebra below
over that field in place of $\F_p$. Products matching the
prescribed multiplicities never use a missing slot, so their
coefficients lie in the original field and independence descends
by invariance of rank.
For each $a$ as there with $\sum a_i=2s$, define
\[
 h_j=j-\sum_{i=1}^5\max(0,j-a_i).
\]
\begin{prop}\label{fiveformula}
For $0\le j\le s-\max_i a_i$ use $\max(0,h_j+1)$ products
of order $j$ in Lemma~\ref{merge}. These numbers give the
full Smith formula there. All products may be made of pairs
and four-slot blocks. The conclusion holds for arbitrarily
many slots at every prime admitting the stated directions.
\end{prop}
\begin{proof}
We first give an upper bound for $D(a)$ by orders of vanishing
at the five fixed points $[x_i]$. In the five local variables
$t_i$ a nonzero multihomogeneous invariant has a nonzero Taylor
polynomial. Its first homogeneous component $f_j$ descends to
a binary form on the quotient of the five-dimensional tangent
space by infinitesimal projective transformations. Indeed,
over characteristic zero a projective transformation near
the identity acts by the infinitesimal translation to first
order, and the homogeneous scalings change the section by
a unit of constant term one. Substituting arguments of size
$\epsilon$ and comparing the $\epsilon^j$ coefficient gives
invariance under all these translations. Evaluation of the
three-dimensional space of vector fields on the projective
line at any three distinct points is invertible, since these
fields are sections of $\mathcal O(2)$. Thus the images of
any two coordinate axes form a basis of the quotient plane.

The form $f_j$ has degree at most $a_i$ in $t_i$, so as a binary
form it vanishes along the image of axis $i$ to multiplicity
at least $l_i=\max(0,j-a_i)$. These five lines are distinct.
The allowed dimension is therefore at most $\max(0,h_j+1)$.
Also $j\le s-\max_i a_i$. Send a point of maximal degree to
infinity and hold its vector at $(0,1)$, writing the others
as $(1,t)$. The diagonal torus forces total polynomial degree
$s-\max_i a_i$ in these affine coordinates. Restriction does
not increase the available degree, and the restricted polynomial
is nonzero by transitivity and homogeneity. These bounds hold
on each successive vanishing quotient. If $\max a_i>s$ the
invariant space is zero.

We attain every bound modulo $p$. The determinant on the
quartet omitting type $i$ has initial linear form $L_i$ with
nonzero coefficients at every other type by Lemma~\ref{val}.
These five forms span a plane over $\F_p$ and no two are
proportional. In fact they vanish on infinitesimal projective
motions by the same first-order calculation applied directly
to these determinant forms, which transform by a power of
the determinant under a common linear change. This argument
uses the projective Lie algebra, so the three vector fields
are defined integrally using all two-by-two matrices modulo
scalars. Evaluation at three distinct reductions is invertible.
Different missing coordinates imply nonproportionality.

Take $j$ with $h=h_j\ge0$ in the specified range. It satisfies
$2j\le s$ since $\sum l_i\ge5j-2s$. Use $k'_i$ copies of the
quartet omitting $i$, where
\[
 \sum k'_i=j,\qquad
 l_i\le k'_i\le u_i=s-j-a_i .
\]
The remaining multiplicities are $a_i-j+k'_i$, nonnegative
and at most half their sum $2s-4j$. They can be paired
across types by repeatedly pairing two largest multiplicities,
which preserves this inequality. The pairs contribute nonzero
constant terms. The resulting initial forms up to scalars are
$\prod L_i^{l_i}$ times all products of degree $h$ with caps
$c_i=u_i-l_i$ on the five exponents. These caps are nonnegative,
$c_i\le s-2j$, and
\[
 \sum_i c_i=3s-5j-\sum_i l_i\ \ge\ 2h+s-2j.
\]
Thus after deleting any one cap the sum is at least $h$.
Under precisely this sufficient condition the capped products
span all binary forms of degree $h$. For $h>0$ choose two distinct
positive caps. Decrease either by one, and use induction in
degree $h-1$, since the condition persists. Multiplying the two
resulting spaces by the respective independent linear forms
spans degree $h$. Degree zero is immediate.

We have constructed $h+1$ independent initial forms at each
allowed order, so the rational upper bound is attained.
Lemma~\ref{merge} completes the proof.
\end{proof}

For example if each of five types occurs twice, the part
with no internal arcs has dimension six. It has one generator
of order zero, two of order one and three of order two. A single
leading-coordinate choice would miss a dimension at order two.
The binary-form argument recovers it.

\subsection{Six types via a conic}
Retain the equal-depth hypothesis with six distinct directions.
For $a=(a_1,\ldots,a_6)$ of sum $2s$ put $N(a,j)=0$ outside
$0\le j\le s-\max_i a_i$. Inside this range put
$l_i=\max(0,j-a_i)$, $h=2j-\sum_i l_i$ and define
\[
 N(a,j)=\max(0,h+1)+
 \begin{cases}
 N(a-\mathbf 1,j-2)&\text{if all }a_i>0,\\
 0&\text{otherwise},
 \end{cases}
\]
where $\mathbf 1$ has six unit entries.

\begin{prop}\label{sixformula}
For six types with arbitrary multiplicities, Lemma~\ref{merge}
applies with $N(a,j)$ products of order $j$. Pairs, quartets
and six-slot determinants suffice.
\end{prop}
\begin{proof}
The same tangent quotient as above now has dimension three.
Any three coordinate images are independent, by evaluation of
projective vector fields on the complementary three points.
Their projective classes $P_i$ in the quotient plane thus have
no three collinear, both rationally and after reduction. An
initial polynomial is a ternary form of degree $j$ vanishing
at $P_i$ to multiplicity $l_i$ or higher, since translation in
the corresponding vector direction has degree at most $a_i$.
The torus bound $j\le s-\max a_i$ persists. A quartet omitting
$i,k$ has initial form the line through $P_i,P_k$, up to a
unit. The six-slot determinant has nonzero quadratic initial
form $Q$ by Lemma~\ref{val}. It vanishes at all six points
by multiaffinity. The resulting conic is smooth even after
reduction, since two lines cannot contain the six points.
These determinant forms descend to the quotient over both
fields by the first-order projective action used above.

We bound the space of ternary forms with these multiplicities
over the fraction field. If some $a_i=0$, multiplicity $j$
at $P_i$ makes the form binary by projection from $P_i$.
The five remaining points project to distinct points and the
bound is $\max(0,h+1)$ as in Proposition~\ref{fiveformula}.
That proposition also realizes the bound after reduction
using the five remaining types. Otherwise restrict to the
conic, parametrized by the projective line since it has a
rational point. The restriction has degree $2j$ and loses
at least $\sum l_i$ degrees to the prescribed zeros, hence
its image has dimension at most $\max(0,h+1)$. The kernel
is divisible by $Q$. Its quotient has degree $j-2$ and
multiplicities at least $\max(0,l_i-1)$ by smoothness.
These are precisely the new lower bounds for
$(a-\mathbf 1,j-2)$, and the torus cutoff decreases by two.
Induction gives the claimed upper bound on each vanishing
quotient. The kernel contribution is realized modulo $p$
by appending one six-slot block to each inductive product.
For $j<2$ the kernel is zero.

It remains to realize the restriction bound modulo $p$ when
$h\ge0$. Then $2j\le s$ since $\sum l_i\ge6j-2s$.
Choose integers $e_i$ of sum $2j$ with
\[
 l_i\le e_i\le U_i=\min(j,s-j-a_i).
\]
View $e_i$ as degrees of a loopless multigraph on the six
points. Such a graph exists by pairing two largest positive
degrees successively, since none exceeds $j$. Use a quartet
omitting the endpoints of each edge. The leftover counts
$a_i-j+e_i$ are nonnegative, sum to $2s-4j$ and are at most
$s-2j$, so they can be paired across distinct types.

On the parametrizing line each edge contributes the product
of the two linear factors of its endpoints up to a unit.
After removing the fixed factors of exponents $l_i$, these
products give every degree-$h$ monomial in the six linear
forms with exponent caps $U_i-l_i$. The caps are nonnegative.
For any omitted index $t$ we have
\[
 \sum_{i\ne t}U_i+l_t\ge2j.
\]
Indeed, if at least two of the five upper bounds equal $j$
this is immediate. With exactly one such bound the left side
is at least $j+4(s-j)-2s+a_t+l_t\ge2s-2j$.
With none it is at least $5(s-j)-2s+a_t+l_t\ge3s-4j$.
Both suffice. Hence deleting any cap leaves a sum at least
$h$. The binary spanning argument above now gives $h+1$
independent restrictions. Together with the kernel products
they are independent before restriction. The rational upper
bounds and residual lower bounds therefore agree, proving
the claim.
\end{proof}

For six types each occurring twice the part without internal
arcs has order counts $1,3,6,4,1$ at orders zero through four.
The final generator uses two copies of the conic.

\section{Arbitrary multiplicities through ten slots at equal depth}\label{ten}
We now allow any number of types in Section~\ref{repeat},
with $\sum n_i\le10$. The following finite combinatorial
verification has no prime or depth parameter.
For a tuple $a$ delete zero entries and sort in increasing order.
For even subsets $B$ of the type indices let $\mathbf 1_B$ denote
the incidence vector and $I_B$ its selector as before. Define
\[
 \mathcal U(0)=\{0\},\qquad
 \mathcal U(a)=\bigcup_{B}
 \bigl(\mathbf 1_{I_B}+\mathcal U(a-\mathbf 1_B)\bigr),
\]
where $B$ contains the first positive type, uses only positive
types and has even size at least two. During the recursion keep
the initial index order, without sorting again.
Each vector of $\mathcal U(a)$ gives a product of blocks.
Its initial polynomial has that leading monomial with unit
coefficient, by multiplicativity in lexicographic order even
when several slots are merged. Its order is the sum of the
entries of the vector.

For $s=1,\dots,5$ and $\sum a_i=2s$ the enumeration gives
\[
\begin{array}{c|rrrrr}
s&1&2&3&4&5\\\hline
\text{partitions with }\max a_i\le s&1&3&7&15&30\\
\sum D(a)&1&4&14&53&198\\
\sum |\mathcal U(a)|&1&4&14&53&197
\end{array}
\]
For reproducibility the complete loop is as follows. Generate
nondecreasing tuples by appending an integer from the preceding
entry (initially one) to the smaller of $s$ and the remaining
sum until that sum is zero. For each tuple compute $D(a)$ by
the coefficient difference above. For $\mathcal U$, return the
singleton zero vector at zero, and otherwise iterate over
all subsets of positive positions with even cardinality
containing the first positive position, adding the selector
of each to all vectors returned by subtracting that subset.
Discard duplicates before counting. The sole failure of equality
is $(2,2,2,2,2)$, where five vectors are obtained instead of six.
This proves the following statement using Proposition~\ref{fiveformula}
for that tuple. The empty tuple contributes one constant, and
if $\max a_i>s$ the dimension is zero by the torus bound in the
same proof.
\begin{prop}\label{mergedten}
For a total of at most ten slots of arbitrarily repeated types
at equal depth, distinct modulo $p$ between types,
Lemma~\ref{merge} applies. In its Smith rule take order
$\sum_j v_j$ for each vector $v\in\mathcal U(a)$, except for
the exceptional tuple where the order counts are $1,2,3$ at
orders zero, one and two. In particular this permits every
multiplicity pattern among at most ten cyclic sublattices
of index $p$ of one lattice.
\end{prop}

\section{Splitting any number of double directions through ten slots}
\label{twigs}
We can also vary the length of each shared path independently.
Keep $d>0$ fixed and suppose that every residual direction is
occupied by one or two slots, now allowing the latter lattices
to differ. For each such pair $i,i'$ choose representatives with
$1\le c_i=v_p(\det(x_i,x_{i'}))\le d$.
When the lattices agree one can achieve $c_i=d$ by changing one
continuation by $p^d$ times a complementary vector.
Choose a common complement $z_i=z_{i'}$ and scale by units
so that the lifts satisfy $x_i\equiv x_{i'}\pmod p$ while
retaining the stated finite determinant valuation. At different residual
directions brackets are units.

\begin{prop}\label{twigsprop}
For at most ten slots under these conditions $\HH(S)_p$ is
generated by products of primitive determinant classes.
\end{prop}
\begin{proof}
Use the lowest homogeneous piece of the evaluation in
$x_i+p^dt_i z_i$, in the space of polynomials affine in every
labelled variable. In a block of size $2r$ containing $k$
complete pairs and $2(r-k)>0$ other slots from distinct directions,
divide $G_B$ by $p^{d(r-1)}$. Its degree $r-1$ part modulo $p$
is up to a unit
\begin{equation}\label{split}
              \prod_{\text{complete pairs }i}(t_i-t_{i'})
                     \ \cdot\ L ,
\end{equation}
where $L$ is the initial polynomial of the block on the
$2(r-k)$ other slots. Indeed the determinant calculation of
Lemma~\ref{val} requires each pair to be split between the
selector and its complement to give a unit. Exchanging the two
members negates the coefficient since their Veronese vectors
agree modulo $p$. In the Vandermonde products, each complete
pair contributes one bracket with each other slot and two with
each other complete pair. These products are units independent
of the selector up to signs. More precisely, put complete pairs
first, each consecutively, and use their first member in the
selector. The shuffle sign for the remaining positions then
differs from the smaller determinant sign by a constant.
This proves \eqref{split}, also in characteristic two.

Fix a subset $K$ of the double directions. Remove their two slots
each and merge the remaining variables by type. Unless nothing
remains, Proposition~\ref{mergedten} supplies $D(a)$ products
with independent initial polynomials, where the remaining
multiplicities are $a_i\in\{0,1,2\}$. Here we use just the
polynomial part of that proposition, including the binary-form
construction in its exceptional case. Label the slots again,
and insert all pairs in $K$ into any one block of each product.
Formula~\eqref{split} gives the factor $\prod_{i\in K}(t_i-t_{i'})$
times a polynomial whose diagonal restriction in the remaining
pairs is the chosen one.

These leading polynomials are independent across $K$.
In the space on a pair the kernel of identifying the arguments
is the line spanned by $t_i-t_{i'}$, with complement spanned by
$1,t_i,t_it_{i'}$. Filter the full tensor product by the number
of these kernel factors. The graded piece with exactly $|K|$
kernel factors splits by the specified set $K$, and its image
for our products is independent by the diagonal restriction
just computed. The character identity of Lemma~\ref{merge}
gives the full required count unless all directions are double,
in which case one dimension for the empty remainder is missing.

In that case take the single determinant on all $2m$ slots
and divide it by $p^{d(m-1)+\min_i c_i}$. At degree $m-1$
a selector must leave some pair unsplit. The Vandermonde
valuation exceeds the baseline $d(m-1)$ by at least $\min c_i$,
with equality when exactly one pair of least contact is
unsplit and all others are split. Higher degrees have valuation
at least $dm$. Thus the class is integral and primitive and
its first nonzero homogeneous piece modulo $p$ has degree
$m-1$. The other products have at least two blocks because
the remaining nonempty type list contains a repeated type.
Their initial degrees are at most $m-2$. Independence of
initial polynomials in each degree gives independence of the
actual reductions, by taking the lowest degree in a relation.
The primitive classes used are algebraic by balancing, completing
the proof.
\end{proof}

These local results can be mixed independently at different
primes when the hypotheses hold on every required subset.
In particular the double-direction condition and the repeated
equal-lattice condition both pass to subsets. This proves
integral Hodge for the corresponding ten-factor products,
by the K\"unneth argument in Section~\ref{examples}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{new}]
For a common initial segment, apply the Smith correction only to the exponents indexed by the complementary partitions in Proposition~\ref{collision}. Its formula for the last quotient applies for $m\ge2$, including $c=d_1$ when that quotient is zero. For six types use Proposition~\ref{sixformula}. For fewer types use the preceding lower-dimensional calculations, which do not require additional residue directions. At ten or fewer positions use Proposition~\ref{mergedten} for a repeated lattice in each occupied direction and Proposition~\ref{twigsprop} for splitting pairs. In each case the constructed classes span after completion, which is the local assertion. Passage to all subsets is needed only for the global consequence.
\end{proof}
\section{Code and reproducibility}
Run \texttt{python check.py} with Python 3 and python-flint. The program
enumerates selectors through sixteen slots, checks their number
and tests the rank of a generator set by direct determinant
evaluation at ten slots modulo eleven. It independently computes
the Smith factors for the divisor inclusion in a saturated ambient
lattice in that example. Run \texttt{python branches.py} for the finite selector enumeration
of Section~\ref{ten}, checks of the five-type dimension formula
and an independent Smith calculation for the end collision and
five repeated pairs. Run \texttt{python six.py} for an
independent character count against the conic recursion through
total degree forty. These tests supplement the proofs.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908738}{10.5281/zenodo.25908738}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The arguments are presented for independent review. No formal verification is claimed.

\end{document}